\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A sharp divisor cutoff in Chowla sums for quadratic polynomials},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\cE}{\mathcal E}

\newcommand{\Tr}{\mathcal T}

\newcommand{\Res}{\operatorname*{Res}}

\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A sharp divisor cutoff in Chowla sums\\[3pt]
for quadratic polynomials\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $P$ be a fixed irreducible quadratic with positive leading
coefficient. For $m=P(n)$ write $F_Y(m)$ for the value at $m$
of the Dirichlet inverse of $\ind_{[1,Y]}$.
In the sum of $\mu(P(n))$ over $X<n\le2X$ we may replace
$\mu(m)$ by $F_{X^{-\nu}\sqrt m}(m)$ with error
$O_A(X(\log X)^{-A})$ for each fixed $0<\nu<1/55$ and $A>0$.
This restricts the prime factors of $m$ to
$O_P(X^{1-\nu})$. We obtain the corresponding result for
Liouville by a convolution over squares.

For $Y=t\sqrt m$ the limiting mean difference is an explicit
piecewise linear function of $\log t$. For $P(n)=n^2+1$ it is
$3\log 2/(2\pi)$ on $1/\sqrt5\le t\le 1/\sqrt2$ and zero
on $1/\sqrt{13}\le t\le 1/\sqrt{10}$.
For fundamental discriminant and $0<\nu<1/167$, the optimal
exponent of the error in the first assertion is
$1-2\nu(1-\Theta)$, where $\Theta$ is the supremum of the real
parts of the nontrivial zeros of the Dedekind zeta function of
the quadratic field. For $n^2+1$ both signs of the error attain
this exponent in the sense of upper limits.
\end{abstract}
\tableofcontents
\section{How far can the divisor cutoff move?}\label{sec:question}

The Dirichlet inverse of the constant function $\ind$ is
the M\"obius function $\mu$. If we first set $\ind$ equal to
zero above $Y$, its inverse vanishes on every integer having a
prime factor greater than $Y$. How much does this change a sum
of $\mu(n^2+1)$?

Consider $8^2+1=65$. Both cutoffs $Y=4$ and $Y=6$ give
the value zero in place of $\mu(65)=1$.
For $Y=6$, only one factor in a factorization of $65$ can
exceed $Y$. For $Y=4$, both factors in $5\cdot13$ exceed
the cutoff. These two ways of getting zero give different
terms in the mean. The contribution from two large factors
can survive even when the contribution from one tends to
zero. We will compute the former, including the range in
which the two factors first fit.

\subsect{Notation}
Fix
\[
 P(x)=ax^2+bx+c\in\Z[x],\qquad a>0,\quad
              \Delta=b^2-4ac\ \text{nonsquare}.
\]
Write $K=\Q(\sqrt{\Delta})$, $\chi$ for the primitive
quadratic character of $K$, and
$Z(s)=\zeta_K(s)=\zeta(s)L(s,\chi)$.
For $X$ large we write $m=P(n)$ with $X\le n\le 2X$.
We use Dirichlet convolution $*$, with identity $\ind_{\{1\}}$,
and take either $f=\mu$ or $f=\lambda$, where
$\lambda(d)=(-1)^{\Omega(d)}$ counts prime factors with multiplicity
in the exponent. Set
\[
 S_Y(d)=\ind_{d\le Y},\qquad B_Y=\ind-S_Y,\qquad
 F_Y=(f*\ind)* S_Y^{*-1},\qquad c_j=f*\mu^{*(j-1)} .
\]
Here $Y\ge1$. Thus $F_Y=S_Y^{*-1}$ for $f=\mu$. For
$f=\lambda$, $f*\ind$ is the indicator of the squares.

For $t>0$ and $t\sqrt m\ge1$ throughout the support put
\[
 \cE_V(X,t)=\frac1X\sum_n V(n/X)
                 \{F_{t\sqrt m}(m)-f(m)\}.
\]
We take $V=\ind_{(1,2]}$ or $V\in C_c^\infty((1,2))$
real with integral one. For each value $m$ the parameter
$t\sqrt m$ is held fixed throughout the inversion.

\begin{thm}[A power below the square root]\label{th:power}
For any fixed $0<\nu<1/55$ and $A>0$,
\begin{equation}\label{eq:reduced}
 \sum_n V(n/X)f(m)=
 \sum_{P^+(m)\le X^{-\nu}\sqrt m}
       V(n/X)F_{X^{-\nu}\sqrt m}(m)
          +O_{P,\nu,V,A}(X(\log X)^{-A}),
\end{equation}
where $P^+(m)$ is the largest prime factor of $m$.
The same error bound holds without the condition beneath
the sum.
\end{thm}

In particular one can keep the primes below $X^{54/55+\eps}$
for any fixed $\eps>0$, by taking $\nu$ sufficiently close
to $1/55$. The weights on the remaining integers matter.
For instance $18^2+1=325=5^2\cdot13$.
With $Y=14$, $S_Y^{*-1}(325)=-3$, since
the only factorizations using factors in $(1,Y]$ consist
of the three prime factors in one of their three orders.
Here $\mu(325)=0$. The cancellation of the right side of
\eqref{eq:reduced} for $V=\ind_{(1,2]}$ would give
Chowla's conjecture for this $P$ and $f$.

\subsect{The transition at a fixed ratio}
Let
\[
 \begin{split}
 \rho(q)&=\#\{0\le j<q:P(j)\equiv0\bmod q\},\\
 C(d)&=\lim_{T\to\infty}\frac1T\sum_{b'\le T}\rho(db'),\\
 B(x)&=\sum_{q<x}c_2(q)\rho(q)/q,\qquad
 \Tr_f(u)=\sum_{d\ge1}\frac{c_3(d)C(d)}d(u-\log d)_+ ,
 \end{split}
\]
where $v_+=\max(v,0)$. We will give an Euler product for
$C(d)$. To distinguish the two uses of $B$, the subscript
in $B_Y$ always denotes the cutoff on an individual factor.

\begin{thm}[Uniform formula]\label{th:uniform}
Fix $0<\kappa<1/55$ and set
\[
 \delta=\begin{cases}
       (1-55\kappa)/112 & V=\ind_{(1,2]},\\
       (1-55\kappa)/56 & V\text{ smooth}.
          \end{cases}
\]
Uniformly for $X^{-\kappa}\le t\le X^\kappa$ we have
\begin{equation}\label{eq:main}
 \cE_V(X,t)=
   \int_1^2 V(r)B(\sqrt a\,Xr/t)\dd r
        +\Tr_f(-2\log t)+ O_{P,V,\kappa,\eps}(X^{-\delta+\eps}).
\end{equation}
For some $c_P>0$,
\[
  B(e^u),\ \Tr_f(u)\ll_P \exp(-c_P\sqrt u)
                                         \qquad(u\ge0).
\]
The function $\Tr_f$ vanishes for $u\le0$.
\end{thm}

For fixed $t$, the limiting difference is $\Tr_f(-2\log t)$.
With $P(n)=n^2+1$, set $v=t^{-2}$. Both choices of $f$ give
\begin{equation}\label{eq:flat}
 \lim_{X\to\infty}\cE_V(X,t)=\frac3{2\pi}
 \begin{cases}
    \log v & 1\le v\le 2,\\
    \log 2 & 2\le v\le 5,\\
    \log(10/v) & 5\le v\le10,\\
    0 & 10\le v\le13 .
 \end{cases}
\end{equation}
The zero interval in this formula is due to a cancellation
between four terms. The difference becomes negative just
beyond $13$. Section~\ref{sec:density} will show that one
may average the cutoffs \emph{before} inversion and still
obtain the same constant on either of the two flat intervals.

\subsect{The size of the error}
Let
\[
     \Theta_K=\sup\{\Re s: Z(s)=0,\ 0<\Re s<1\}.
\]
By the functional equation and the nontrivial zeros of
$\zeta$, $1/2\le\Theta_K\le 1$. For a real function $G$
on the positive axis write
\[
         \beta(G)=\limsup_{X\to\infty}
                        \frac{\log |G(X)|}{\log X},
                   \qquad \log 0=-\infty .
\]
We write $G=\Omega_\pm(H)$ for $H$ eventually positive
if both $G/H$ and $-G/H$ have positive upper limit.

\begin{thm}[The error exponent]\label{th:zeros}
Suppose $\Delta$ is a fundamental discriminant. Put
$G(X)=\cE_V(X,X^{-\nu})$, where
\[
 0<\nu<1/167 \quad\text{for }V=\ind_{(1,2]},\qquad
 0<\nu<1/111 \quad\text{for smooth }V .
\]
Then
\begin{equation}\label{eq:exponent}
                      \beta(G)=-2\nu(1-\Theta_K).
\end{equation}
If $Z$ has no real zero on $[1/2,1)$, then
\[
 \beta(G_+)=\beta((-G)_+)=\beta(G),\qquad
             G(X)=\Omega_\pm(X^{-\nu}(\log X)^2).
\]
The last conclusions hold in particular for $P(n)=n^2+1$.
\end{thm}

For fundamental $\Delta$ and any one such $\nu$, the bound
$G(X)\ll_\eps X^{-\nu+\eps}$ for each $\eps>0$ is thus
equivalent to the assertion that every nontrivial zero of
$Z$ lies on the critical line. Every quadratic field occurs,
using $P(x)=x^2-\Delta/4$ for even fundamental $\Delta$
and $P(x)=x^2+x+(1-\Delta)/4$ for odd fundamental $\Delta$.
The proof of \eqref{eq:exponent} uses the location of the
rightmost zeros as a parameter. It is independent of the
work on Dirichlet $L$-functions announced by Alp\"oge
\cite{Alpoge}.

There is also a conclusion for arbitrary discriminant. Write
$\Theta_K^*$ for the supremum defining $\Theta_K$ with
only nonreal zeros included. Let $J(w)$ be the continuation
of $\int_{X_0}^\infty G(X)X^{-w}\dd X/X$, with $X_0$
sufficiently large. It is given in \eqref{eq:J}. Define
\[
  G^*(X)=G(X)-\sum_{-\nu\le b'\le0}
                 \Res_{w=b'}\{J(w)X^w\},
\]
summing over the finitely many real poles. Each subtracted
term is a power of $X$ times a polynomial in $\log X$,
independent of $X_0$. The sum is empty if $Z$ is nonzero
on $[1/2,1)$.

\begin{thm}[Oscillations after removing real poles]\label{th:all}
For any $P$ as above and $\nu$ as in Theorem~\ref{th:zeros},
\[
   -\nu\le\beta(G)\le -2\nu(1-\Theta_K),\qquad
             G^*(X)=\Omega_\pm(X^{-\nu}(\log X)^2).
\]
For fundamental $\Delta$ we have also
\[
    \beta((G^*)_+)=\beta((-G^*)_+)=-2\nu(1-\Theta_K^*).
\]
\end{thm}

In particular if $\Theta_K=1/2$, the equality $\beta(G)=-\nu$
holds for every such $P$ giving the field $K$.

\subsect{Relation to previous work}
The polynomial is fixed throughout. For results using
variation in its coefficients see Browning, Sofos and
Ter\"av\"ainen \cite[Theorem~1.5]{BST} and, for $n^2+h$,
Grimmelt, Merikoski, Pandey and Pascadi
\cite[Theorem~1.3]{GMPP}. For upper bounds on the number
of smooth values see Mine \cite[Theorem~1.1]{Mine}.
In \cite[Section~1]{Select} the sign is summed on values
selected by a divisor with few prime factors. Here we
keep a weighted sum over all values with the indicated
bound on their prime factors.

Our starting point is the inversion in \cite[Section~5]{Co}. There the cutoff is
smooth, equal to one up to $Xe^{-2W}$ and zero from
$Xe^{-W}$ onwards, in a range
$C_P(\log\log X)^2\le W\le 10^{-6}\log X$. For a fixed
smooth cutoff profile $\Phi$ the error in
\cite[Theorem~5.1]{Co} is $O_{P,\Phi}(XW/\log X)$.
Choosing $W/\log X$ small gives an arbitrarily small
fixed relative error. Theorem~\ref{th:power} lets us
fix the power in advance and then obtain every logarithmic
saving.

We use the two estimates on roots in
\cite[(9.1), (9.2)]{Pouly2026Neighbors}, proved there for the sieve on
prime moduli. Section~\ref{sec:roots} adapts the stopping
point to a multiplicative coefficient. In
Section~\ref{sec:ends} we treat moving endpoints as in
\cite[Section~11]{Pouly2026Neighbors}, retaining the smaller variation
that occurs for smooth $V$. In Section~\ref{sec:density} the two free factors
produce an interval in logarithmic coordinates of length
$(u-\log d)_+$. This is where the changes of slope in
\eqref{eq:flat} enter.

The last two sections use the relation between poles of
Dirichlet series and oscillations of summatory functions.
For the distinction between real and nonreal zeros in
Mertens sums over number fields see Hu, Kaneko, Martin
and Schildkraut \cite[Section~2.3]{HKMS}. For the effect
of individual Euler factors and the choice of a zero
see Martin and Yip \cite[Section~3]{MartinYip}.
The two terms in \eqref{eq:main} sample zeros of the same
zeta function at different scales. We have to show both
that the local factors leave a pole and that the second
scale cannot cancel all the poles that determine
\eqref{eq:exponent}.

\section{One free factor and two free factors}\label{sec:roots}

We first identify the coefficients required from the
estimates on roots. The second correction will use only
a free variable against a short factor. The first requires
the full exponent for a signed multiplicative coefficient.

\subsect{Expanding the inverse}
For $(\lfloor Y\rfloor+1)^3>m$ one has the identity
\begin{equation}\label{eq:inverse}
       F_Y(m)= f(m)+(c_2*B_Y)(m)+(c_3*B_Y*B_Y)(m).
\end{equation}
This is the expansion of \cite[(5.4)]{Co}. Indeed
$S_Y=\ind*(\ind_{\{1\}}-\mu*B_Y)$ and the convolution
cube of $\mu*B_Y$ vanishes up to $m$. For the example
$m=65$ of Section~\ref{sec:question}, already $5^3>65$
at the smaller cutoff. We have $c_2(1)=1$ and
$c_2(5)=c_2(13)=-2$. The two corrections are $-3,2$
for $Y=4$ and $-1,0$ for $Y=6$.

For $Y=t\sqrt m$ in Theorem~\ref{th:uniform},
$Y^3>m$ for large $X$. Write $q$ for the product of all
factors except the last one in each convolution. Then
\begin{align}
 (c_2*B_{t\sqrt m})(m)
  &=\sum_{q\mid m} c_2(q)\ind_{\sqrt m>tq},\label{eq:first}\\
 (c_3*B_{s\sqrt m}*B_{t\sqrt m})(m)
  &=\sum_{d<1/(st)}c_3(d)
       \sum_{q=dj\mid m}\ind_{tq<\sqrt m<q/(ds)}.
                                                        \label{eq:second}
\end{align}
In the second line $s$ can vary in the same range as $t$.
The inequalities are strict. In particular $q\ll_P X^{1+\kappa}$
in both lines and $d<X^{2\kappa}$ in \eqref{eq:second}.

\subsect{Two inputs on roots}
Let $e(x)=\exp(2\pi i x)$,
\[
           w_h(q)=\sum_{\substack{0\le j<q\\q\mid P(j)}}e(hj/q),
\]
and let $\tau$ denote the number of positive divisors.
For $Q\ge2$ put
\[
       y=Q^{1/28},\qquad z=(2Q)^{1/3},\qquad U=\sqrt{2Q}\,y .
\]
For $1\le |h|\le Q^{1/56}$ and every interval
$I\subset (Q,2Q]$ we use
\begin{align}
  \sum_{b'\le U}\tau(b')^D\max_{J\ \mathrm{interval}}
     \abs{\sum_{\substack{b'j\in I\\j\in J}}w_h(b'j)}
      &\ll_{P,D,\eps} Q^{55/56+\eps},                       \label{eq:I}\\
  \abs{\sum_{\substack{y\le b'\le z\\b'l\in I}}
             \alpha_{b'}\beta_l w_h(b'l)}
      &\ll_{P,D,\eps} Q^{55/56+\eps}.                       \label{eq:II}
\end{align}
Here $D\ge1$ is fixed, $|\alpha_{b'}|\le\tau(b')^D$ and
$|\beta_l|\le\tau(l)^D$. These are exactly the estimates
\cite[(9.1), (9.2)]{Pouly2026Neighbors}. No coprimality is assumed in the products.
They are the only estimates on the distribution of roots
used in this paper. They arise in the sieve initiated by
Duke, Friedlander and Iwaniec \cite{DFI}. For a single multiplicative weight constant on primes,
\cite[(1.7)]{Pouly2026Neighbors} saves $1/66$ in the exponent. The following
variant of the proof in \cite[Section~10]{Pouly2026Neighbors} saves $1/56$.
The change is in where we stop inclusion-exclusion when
one of two large primes has been marked.

We recall a way to impose comparisons in \eqref{eq:II}.
Suppose each side carries one real number, with polynomially
many possible labels, and the number on one side must be
smaller than the other. Rank all values together, breaking
ties according to the required inequality. Expand the test
for a positive difference of ranks on a cycle of length
between two and four times the length of the list. Its
Fourier coefficients have sum of absolute values
$O(\log(2Q))$, by summing a geometric progression. This
separates the labels at a logarithmic cost, even before
grouping several factorizations on a side.

\begin{lem}\label{lem:mult}
Let $g$ be multiplicative, with
$|g(q)|\le \tau(q)^D$ for $q\le 2Q$.
Suppose $g(p)=\gamma$ for all primes $z<p\le2Q$.
For $I,h$ as above,
\[
           \abs{\sum_{q\in I} g(q)w_h(q)}
                      \ll_{P,D,\eps} Q^{55/56+\eps}.
\]
In particular this holds for $c_2$ and $|c_2|$.
\end{lem}

\begin{proof}
Write $q=uv$, where $u$ contains the full prime powers
in $q$ at primes up to $z$. If $u\ge y$, take the primes
in $u$ with repetitions, in decreasing order, stopping
at the first product $b'$ reaching $y$. Then
$y\le b'\le\max(z,y^2)=z$. For $q=b'l$ and
$p=P^-(b')$, its least prime factor, the conditions are
\[
  P^+(b')\le z,\qquad b'/p<y,\qquad
       \max(\{1\}\cup\{r\le z:r\mid l,\ r\text{ prime}\})\le p .
\]
When the last inequality is strict the weight is
$g(b')g(l)$. In the equality case fix the valuations $i,j$
at the common prime in $b',l$ and use
$g(b'/p^i)g(p^{i+j})g(l/p^j)$, placing the middle
factor on the first side at a cost $O_D((\log 2Q)^D)$.
The prime is determined separately
on either side under the equality. There are $O(\log^2 Q)$
choices of the valuations, and comparisons separate the
two sides. This gives the bound by \eqref{eq:II}.

When $u<y$, the factor $v$ is larger than one and has at
most two prime factors with multiplicity. On $P^-(v)>z$
we may use
\[
          g(v)=\gamma+
         (\gamma^2-\gamma)
         \sum_{\substack{v=pw,\ p\ \mathrm{prime}\\z<p\le w}}1
\]
apart from squares. The total cost of correcting the
squares is $\ll_\eps Q^{1/2+1/56+\eps}$, by summing
$\sqrt{2Q/u}$ and using $\rho(q)\ll_{P,\eps}q^\eps$.
For this last estimate, the roots at good primes lift
uniquely and the numbers $\rho(p^j)$ at the exceptional
primes are bounded in terms of $P$. Indeed
$(2an+b)^2=4aP(n)+\Delta$ reduces the assertion to a
square congruence with fixed nonzero right side, with a
bounded loss at primes dividing $2a$.

In the term with no marked prime put $w=v$.
In the marked term keep $w\ge p$. It remains in both
terms to impose $P^-(w)>z$. Stop inclusion-exclusion at
$y/u$ by writing
\begin{align*}
 \ind_{P^-(w)>z}
   &=\sum_{\substack{b'\mid w,\ b'<y/u\\P^+(b')\le z}}\mu(b')\\
   &\quad+\sum_{\substack{b'\mid w,\ P^+(b')\le z\\
              b'/P^-(b')<y/u\le b'}}
       \mu(b')\ind_{P^-(w/b')\ge P^-(b')}.
\end{align*}
We take $P^-(1)=\infty$ and $P^+(1)=1$.
To see the equality, order the selected primes of a
squarefree divisor in decreasing order. After the first
product reaching $y/u$, all further choices come from
the strictly smaller primes. Their signed sum gives the
displayed indicator.

Put $w=b'j$. Before the stopping point $j$ is free.
The outer factor in \eqref{eq:I} is $ub'$ or $upb'$.
In the marked case $p\le\sqrt{2Q/u}$ and
\[
                         upb'<py\le U .
\]
The remaining conditions on $j$ give an interval. This is
why the stopping point includes the part $u$ already set
aside.

At the stopping point $b'\le z$, since a composite $b'$
satisfies $b'<(y/u)^2$. For $b'\ge y$ take $b'$
as the short variable in \eqref{eq:II}, with $u$ on the
other side. The two stopping inequalities compare $b'$
and $b'/P^-(b')$ with $y/u$. For $b'<y$ use $ub'$
as the short variable, since $y\le ub'<y^2$. The remaining
comparisons are $P^-(j)\ge P^-(b')$ and, with the mark,
$p/j\le b'$. Thus $p$ and $j$ stay together. The number
of representations of a grouped factor is bounded by a
fixed power of its divisor function throughout. This gives
\eqref{eq:II} in the last terms and proves the lemma.
\end{proof}

\section{Counting a root between moving endpoints}\label{sec:ends}

We replace $q\mid P(n)$ by its density $\rho(q)/q$ in
\eqref{eq:first} and \eqref{eq:second}. We integrate the
resulting weights in the argument of $P$. The difference
between a fixed interval and a smooth weight occurs in
the variation of one Fourier coefficient.

\begin{prop}\label{prop:root}
With the parameters of Theorem~\ref{th:uniform}, put
$m_r=P(Xr)$ and let $s,t\in[X^{-\kappa},X^\kappa]$.
Write
\[
  A_{s,t}(z)=\sum_{\substack{d,j\ge1\\sz<j<z/(dt)}}
                 c_3(d)\frac{\rho(dj)}{dj}.
\]
Then with $E=X^{-\delta+\eps}$ we have
\begin{align}
 \frac1X\sum_n V(n/X)(c_2*B_{t\sqrt m})(m)
  &=\int_1^2 V(r)B(\sqrt{m_r}/t)\dd r + O(E),
                                                       \label{eq:densone}\\
 \frac1X\sum_n V(n/X)(c_3*B_{s\sqrt m}*B_{t\sqrt m})(m)
  &=\int_1^2 V(r)A_{s,t}(\sqrt{m_r})\dd r + O(E).
                                                       \label{eq:denstwo}
\end{align}
\end{prop}

\begin{proof}
We estimate the errors before division by $X$. For
$q\le X^{1-\delta}$ each root costs $O_V(1)$ by counting
on an interval and partial summation. The total on these
moduli is $O_\eta(X^{1-\delta+\eta})$ for each $\eta>0$.
On a remaining dyadic interval $Q<q\le2Q$ we have
\[
           X^{1-\delta}/2\le Q\ll_P X^{1+\kappa}.
\]
Define
\[
              \xi(x)=\frac{\sqrt{4ax^2+\Delta}-b}{2a}
                         \quad(x\text{ large}).
\]
Thus $P(\xi(x))=x^2$. The variable $y=n/q$ has weight
$V(qy/X)$ and lower endpoint
$l(q)=\xi(tq)/q$. In \eqref{eq:second} it also has upper
endpoint $h_d(q)=\xi(q/(ds))/q$. The arguments of $\xi$
are large, since $d<1/(st)$. Periodize this weight with
its interval restriction by summing over the integer
translates of $y$. Its values at the roots divided by
$q$ count exactly the required integers. Its constant
Fourier coefficient, summed over the roots, gives the
corresponding integral times $X\rho(q)/q$ before the
sum on $q$.

\subsect{Partial summation on the moduli}
For each integer frequency $h$ with $1\le |h|\le Q^{1/56}$,
a Fourier coefficient depending on $q$ with supremum plus
total variation at most $E_h$ costs
\begin{equation}\label{eq:cost}
                 \ll_\eta E_h Q^{55/56+\eta}
\end{equation}
by Lemma~\ref{lem:mult} in the first case. Here the
implicit constants may also depend on $P,V,\kappa$.
In the second case the coefficient can vary separately
for each $d$. Indeed $d<X^{2\kappa}\le Q^{1/2}$ for large
$X$. Apply partial summation separately on $j$ and use
the sum of the maxima in \eqref{eq:I}. Both bounds hold
with the absolute values of the arithmetic coefficients
in the sums over $q$ and $d$. The zero frequency with
these absolute values and unit weight costs
$O_\eta(Q^{1+\eta})$.

\subsect{Smoothing in one period}
Choose a small $\eta>0$, then a large integer $J$.
Let $H\le Q^{1/56}$ and $\omega=X^\eta/H<1/10$.
Convolve the periodized weight with the dilation to radius
$\omega$ of a smooth function of mass one supported in
$[-1,1]$. Take its moments of orders $1,\ldots,J-1$
zero, by a linear combination of distinct dilations and
the Vandermonde determinant. The constant coefficient
is unchanged. At a nonzero frequency the original
coefficient is $O_V(1/|h|)$ by bounded variation on the
line. The multiplier is $O_J((1+|h|\omega)^{-J})$, so
the total cost beyond $H$ is
$O_{J,\eta}(Q^{1+\eta}X^{-J\eta})$.

At each jump add a bound for the points within
$\omega$ of it modulo one. A nonnegative smooth
majorant is the periodization of a fixed bump, dilated
to the scale $\omega$ and at least one on the required
interval. It has constant coefficient $O(\omega)$ and
nonzero coefficients
\[
              b_h e(-h y_0),\qquad
       |b_h|\ll_J \omega(1+|h|\omega)^{-J-1}
\]
at a jump $y_0$. These admit the same tail bound. For
each jump, at most one translate of a given point meets
its $\omega$-neighbourhood. On that translate the difference
is $O_{V,J}(1)$ by the bounded integral of the absolute
kernel. The regular translates will be treated separately.
This convention includes points exactly on the endpoints. We use absolute values
of the arithmetic coefficients for these majorants.

\subsect{The ends of an interval}
Intersect the interval in $y$ with $(X/q,2X/q]$.
For fixed $d$ the condition of a nonempty intersection
restricts $q$ to an interval, using monotonicity of $P$
on $[X,2X]$. Possible equalities at a single point can
also be dealt with by the jump majorants.
The actual endpoints have variation $O_P(X/Q)$ on this
interval. For example, before intersection each moving
root endpoint has the form
\[
 \frac{\xi(c'q)}q
   =\frac{c'}{\sqrt a}-\frac b{2aq}
                      +O_P(1/(c'Q^2)),\qquad c'\ge X^{-\kappa}.
\]
The remainder has variation of the same order as its
bound, by differentiation. Taking maxima and minima
with $X/q$ and $2X/q$ gives the assertion.

The coefficients of the interval at $h\ne0$ are differences
of two phases divided by $2\pi i h$. We may take
$E_h\ll_V |h|^{-1}+X/Q$ in \eqref{eq:cost}, also for
each jump majorant. The smoothing is exact off the jump
neighbourhoods. Thus the cost on this dyadic interval is
\begin{equation}\label{eq:sharp}
 \ll_{J,\eta} Q^{1+\eta}(\omega+X^{-J\eta})+
                  Q^{55/56+\eta}(\log(2H)+HX/Q).
\end{equation}
Choose $H=\lfloor Q X^{\delta-1}\rfloor$ with
$\delta=(1-55\kappa)/112$. For $H\le20X^\eta$ use the
elementary counting bound as for small $q$. Otherwise
$H\le Q^{1/56}$ since $(1+\kappa)55/56=1-2\delta$.
The bound \eqref{eq:sharp} is
$O(X^{1-\delta+O(\eta)})$.

\subsect{A smooth weight on the integers}
Here only $l(q)$ and possibly $h_d(q)$ give jumps.
Their variations are $O_P(1/Q)$ by the preceding expansion.
For the integral
\[
       \int_{l(q)}^{h_d(q)} V(qy/X)e(-hy)\dd y
\]
with a possible infinite upper endpoint, the supremum is
$O_V(1/|h|)$. Its variation in $q$ is
$O_{P,V}(1/|h|+1/Q)$. Differentiation of the integrand
costs $O_V(1/(Q|h|))$ for the integral, by parts in $y$.
The boundary terms cost the variations just calculated.
The jump majorants also have the required variation.
Consequently $HX/Q$ in \eqref{eq:sharp} is replaced by
$H/Q$. Away from jumps Taylor's theorem and the vanishing
moments add an error
\[
      \ll_{J,\eta}Q^{1+\eta}(1+X/Q)(\omega Q/X)^J .
\]
This follows by counting the $O(1+X/Q)$ translates in the
support. We use $H=\lfloor Q^{1/56}\rfloor$.
Now $\omega Q/X\ll X^{-\delta+\eta}$ for
$\delta=(1-55\kappa)/56$. Taking $\eta$ sufficiently small
in terms of $\eps,\delta$, then $J$ sufficiently large,
proves the error bounds in both cases after summing
the dyadic intervals.
\end{proof}

\section{The interval left by two large factors}\label{sec:density}

With the root estimates in place we need the harmonic
sum of $\rho(dj)$ over the possible values of $j$ in
\eqref{eq:denstwo}. The leading term in the count of
roots will determine every slope.

\begin{lem}\label{lem:local}
For $d\ge1$ and $U\ge1$ we have
\[
  \sum_{j\le U}\rho(dj)= C(d)U+O_{P,\eps}(d^\eps U^{1/2+\eps}).
\]
Writing $R_{p,e}(x)=\sum_{j\ge0}\rho(p^{e+j})x^j$, we have
\begin{align}
 C(1)&=L(1,\chi)\prod_p (1-1/p)(1-\chi(p)/p)R_{p,0}(1/p)>0,
                                                     \label{eq:C1}\\
 \frac{C(d)}{C(1)}
       &=\prod_{p^e\parallel d}
                    \frac{R_{p,e}(1/p)}{R_{p,0}(1/p)} .           \label{eq:Ce}
\end{align}
\end{lem}

\begin{proof}
In the variable $j$ write $\rho(dj)=(g_d*\ind*\chi)(j)$.
The local series for $g_d$ at $p$ is
$(1-x)(1-\chi(p)x)R_{p,e}(x)$ with $e=v_p(d)$.
We multiply these series without dividing by their constant
terms. At $p\nmid 2a\Delta d$ the coefficient of $x$ is
zero since $\rho(p)=1+\chi(p)$. All coefficients are
$O_P(1)$ by the prime power bound in Lemma~\ref{lem:mult}.
Hence
\[
           \sum_{j\ge1}|g_d(j)|j^{-1/2-\eps}\ll_{P,\eps} d^\eps,
\]
as the factors at primes of $d$ cost a bounded amount
each. By the hyperbola method
$\sum_{j\le T}(\ind*\chi)(j)=L(1,\chi)T+O_P(\sqrt T)$.
Convolution gives the claimed error, including the cost
of completing the main term. Its value is
$C(d)=L(1,\chi)\sum_jg_d(j)/j$. The factors for $d=1$
are positive and equal to $1+O_P(p^{-2})$ outside a finite
set, which proves both formulas.
\end{proof}

\subsect{Computing the two densities}
For the second correction fix $r$ and put $U=s\sqrt{m_r}$.
The upper bound on $j$ is $U/(dst)$. For $d<1/(st)$
partial summation gives
\[
   \sum_{U<j<U/(dst)}\frac{\rho(dj)}j
       =C(d)\log\frac1{dst}+
                    O_{P,\eps}(d^\eps U^{-1/2+\eps}).
\]
The bound holds with strict endpoints, including the case
where the interval is shorter than one. For other $d$ both
the sum and the positive part of the logarithm vanish.
Since $U\gg_P X^{1-\kappa}$, summing with weight $c_3(d)/d$
costs $O_\eps(X^{-(1-\kappa)/2+\eps})$ in the error.
Thus \eqref{eq:denstwo} equals
$\Tr_f(-\log(st))+O_\eps(X^{-\delta+\eps})$.
In \eqref{eq:densone} the argument of $B$ can be changed
to $\sqrt a\,Xr/t$ at cost $O_\eps(X^{-1+\kappa+\eps})$.
Indeed the interval swept out contains $O_P(1+1/t)$ integers
and each summand there is $O_\eps(tX^{-1+\eps})$.
Taking $s=t$ and using \eqref{eq:inverse} proves the
formula in Theorem~\ref{th:uniform}.

\subsect{Decay away from the transition}
Define two multiplicative coefficients and their Dirichlet
series by
\[
   a_2(q)=c_2(q)\rho(q),\qquad
   a_3(q)=c_3(q)C(q)/C(1),\qquad
   D_j(s)=\sum_{q\ge1}a_j(q)q^{-s}\quad(\Re s>1).
\]
For $p\nmid 2a\Delta$, the ratio in \eqref{eq:Ce} for
$e\ge1$ is $2p/(p+1)$ if $\chi(p)=1$, and zero otherwise.
Thus $a_j(p)=-j(1+\chi(p))+O(1/p)$ for $j=2,3$.
The prime power coefficients have polynomial growth in
the exponent, uniformly in $p$. We obtain
\begin{equation}\label{eq:D}
       D_j(s)=Z(s)^{-j}E_j(s),\qquad
       E_j(s)\ \text{absolutely convergent for }\Re s>1/2.
\end{equation}

For $i=0,1$ and $T\ge2$,
\begin{equation}\label{eq:pnt}
  \sum_{q\le T} a_j(q)(\log q)^i/q
                         \ll_P \exp(-c_P\sqrt{\log T}).
\end{equation}
Here is the argument, as in the density calculation of
\cite{Co}. The coefficient $u=\mu*(\mu\chi)$ of $1/Z$
satisfies
$\sum_{l\le T}u(l)/l\ll_P\exp(-c_P\sqrt{\log T})$
by the prime number theorem in M\"obius form at fixed
modulus \cite[Chapter~5]{IK} and the hyperbola method.
Indeed the individual series for $\mu$ and $\mu\chi$
at one have values zero and $1/L(1,\chi)$, and their
tails have this bound. Partial summation permits a fixed
power of $\log l$ in the tails, on decreasing $c_P$.

In the convolution in \eqref{eq:D} first cut the argument
of $E_j$ at $T^{1/4}$, then those of the $j$ copies of
$u$ at $T^{1/(2j)}$. The first tail is bounded using
absolute convergence at $3/4$. For each of the other
tails, sum the large argument on its allowed interval
with the preceding bound, taking absolute harmonic sums
in the remaining variables at a cost polynomial in
$\log T$. In the remaining box the product constraint
is automatic. On expanding $(\log q)^i$, at least one
copy of $u$ carries no logarithm, so its harmonic sum
is small. This proves \eqref{eq:pnt}. It gives both
decay estimates in Theorem~\ref{th:uniform} on taking
$T=\exp(u)$ and expanding $u-\log d$ in $\Tr_f$.

\begin{proof}[Proof of Theorem~\ref{th:power}]
Theorem~\ref{th:uniform} with $\kappa=\nu$, $t=X^{-\nu}$
gives the replacement without the prime restriction.
The expansion of $S_Y^{*-1}$ in convolution powers of
$\ind_{\{1\}}-S_Y$ shows that it vanishes on integers with
a prime factor greater than $Y$. For $\lambda$ we must
allow the extra convolution over squares. A surviving
prime $p>Y$ then satisfies $p^2\mid m$. We use
\[
 \#\{(n,d):X\le n\le2X,\ d>D,\ d^2\mid P(n)\}
        \ll_{P,\eps} X^\eps(X/D+X^{2/3})
\]
from \cite[(5.7)]{Co}, with $D\asymp_P X^{1-\nu}$ below
all the cutoffs. The identity \eqref{eq:inverse} gives
$F_Y(m)\ll_\eps m^\eps$ by the divisor bound. The discarded
terms therefore save a power of $X$.
\end{proof}

\subsect{Mixing the cutoffs}
Let $\pi$ be any signed measure of mass one and bounded
total variation on $[X^{-\kappa},X^\kappa]$.
For each $m$ replace $S_{t\sqrt m}$ by
$\int S_{t\sqrt m}\dd\pi(t)$ before taking its inverse.
In the mean difference \eqref{eq:main} the two terms
become respectively
\[
   \iint V(r)B(\sqrt a\,Xr/t)\dd r\dd\pi(t),
       \qquad
   \iint\Tr_f(-\log(st))\dd\pi(s)\dd\pi(t).
\]
The error is uniform for a fixed bound on the total
variation. Indeed the complementary weight is the integral
of the $B_{t\sqrt m}$ and three such factors still cannot
occur, so the mixed form of \eqref{eq:second} applies.
This explains why the double integral involves two
independent cutoff parameters.

\subsect{Two flat intervals}
For $P(n)=n^2+1$ one has $\rho(2)=1$ and $\rho(4)=0$.
The local factors in \eqref{eq:C1} give
\[
            C(1)=L(1,\chi_{-4})/\zeta(2)=3/(2\pi).
\]
For $1\le d<25$ the only nonzero values of $a_3(d)/d$ are
\[
 \begin{array}{c|rrrrrr}
       d&1&2&5&10&13&17\\ \hline
       a_3(d)/d&1&-1&-1&1&-3/7&-1/3 .
 \end{array}
\]
Indeed $C(2)/C(1)=2/3$ and $c_3(p)=-3$. The contributions
at $d=1,2$ give the first flat interval in
\eqref{eq:flat}. Those at $5,10$ then cancel it. For
$13\le v\le25$ the continuation, divided by $C(1)$, is
\[
        -\tfrac37\log(v/13)-\tfrac13\big(\log(v/17)\big)_+ .
\]
At $d=25$ the two functions first differ, since
$C(25)/C(1)=5/3$, whereas $c_3(25)$ is $3$ for $\mu$
and $4$ for $\lambda$. Thus the slope for $\lambda$ in
$\log v$ just after $25$ exceeds that for $\mu$ by $C(1)/15$.

If $1/t^2$ and $1/s^2$ belong to the same flat interval,
their geometric mean $1/(st)$ does too. The constants
therefore persist for any mixture supported on the
corresponding interval of cutoffs.

\section{Which zeros survive the local factors?}\label{sec:local}

The transform of $\Tr_f$ involves $D_3(1+w)/w^2$. To
locate its poles we need the Euler product on the line
$\Re w=-1/2$. Some individual factors can vanish inside
the region of absolute convergence of $E_3$.

Put $x=p^{-s}$ and let
\[
           g_\mu(x)=(1-x)^3,\qquad
           g_\lambda(x)=(1-x)^2/(1+x)
\]
be the local series for $c_3$. For $p\nmid 2a\Delta$ the
factor of $D_3$ at $p$ is
\[
  D_{3,p}(s)=
  \begin{cases}
     1+\dfrac{2p}{p+1}(g_f(x)-1) & \chi(p)=1,\\[4pt]
     1 & \chi(p)=-1 ,
  \end{cases}
\]
by \eqref{eq:Ce}. At the remaining primes the series in
$x$ has constant term one and radius of convergence at
least one, by the prime power bound used in \eqref{eq:D}.

\subsect{Continuation}
For split $p\nmid 2a\Delta$ the factor of $D_3 Z^3$ is
\[
       1-r_f x^2+O(|x|^3+|x|/p),
                   \qquad r_\mu=9,\quad r_\lambda=7 ,
\]
whereas for inert $p\nmid 2a\Delta$ it is $1+3x^2+O(|x|^4)$.
Consequently
\begin{equation}\label{eq:cont}
   D_3(s)=\frac{H_f(s)}
        {Z(s)^3\zeta(2s)^{u_f}L(2s,\chi)^{v_f}},\qquad
     (u_\mu,v_\mu)=(3,6),\quad (u_\lambda,v_\lambda)=(2,5).
\end{equation}
The product for $H_f$ converges absolutely and locally
uniformly for $\Re s>1/3$, since $u_f+v_f=r_f$ and
$u_f-v_f=-3$. The extra local factors multiplying $D_{3,p}$
in $H_f$ are holomorphic and nonzero there. In
$\Re s\ge1/2$ only finitely many primes can give any
zeros of $H_f$, since $D_{3,p}=1+O_P(p^{-1/2})$ uniformly.
Each such factor is periodic in $\Im s$, holomorphic on
$\Re s>0$ and tends uniformly to one as $\Re s$ tends to
infinity. Counting with multiplicity we therefore have
\begin{equation}\label{eq:exceptions}
    \#\{s:H_f(s)=0,\ \Re s\ge1/2,\ 0<\Im s\le T\}
                         \ll_P T\qquad (T\ge1).
\end{equation}

The functions at $2s$ in \eqref{eq:cont} are finite and
nonzero on $\Re s\ge1/2$ except at $s=1/2$, by the
nonvanishing theorem on the line one. At $s=1/2$ the pole
of $\zeta(2s)$ contributes a zero of its reciprocal.
In particular $D_3$ is regular on $[1/2,\infty)$ if $Z$
does not vanish on $[1/2,1)$. For fundamental $\Delta$
we can check the order at individual zeros.

\begin{lem}\label{lem:poles}
Suppose $\Delta$ is fundamental. The series $D_3$ has
meromorphic continuation to $\Re s>1/3$. At any zero
$\rho_0=\beta+i\gamma$ of $Z$ of order $m_0$, with
$1/2\le\beta<1$ and $\rho_0\ne1/2$, the order of its pole
is at least
\[
 \begin{cases}
     3m_0    & \beta=1/2,\\
     3m_0-1  & \beta>1/2,\quad \gamma\ne0,\\
     3m_0-2  & \beta>1/2,\quad \gamma=0 .
 \end{cases}
\]
In the first case the order is exact.
\end{lem}

\begin{proof}
The polynomial is primitive
since a common prime divisor of its coefficients would
make $\Delta/p^2$ an integral discriminant. At $p\mid a$
the root count at every positive power is one if $p\nmid b$
and zero otherwise. The factor of $D_3$ is then $g_f(x)$
or $1$, respectively, by \eqref{eq:Ce}. At $p\nmid a$
we obtain the following table, in which $j\ge2$.
\[
 \begin{array}{c|cc|c}
   \chi(p)&\rho(p)&\rho(p^j)&D_{3,p}(s)\\ \hline
   1&2&2&1+\dfrac{2p}{p+1}(g_f(x)-1)\\[4pt]
  -1&0&0&1\\[2pt]
   0&1&0&1-\dfrac{3p}{p+1}x
 \end{array}
\]
Indeed the simple roots lift uniquely. At $2\nmid a$
with odd $b$, the two possibilities modulo two are distinguished
by $\Delta\bmod 8$. At a ramified odd prime a root modulo
$p^2$ would give a square congruent to $\Delta$ modulo $p^2$,
although $p\parallel\Delta$. At a ramified $2$ with $a$
odd, $(an+b/2)^2\equiv\Delta/4\bmod4$ is impossible
since $\Delta/4$ is $2$ or $3$ modulo $4$.

\subsect{Nonreal zeros}
In $|x|<1$ all zeros of the local factors in the table
are simple and positive real. In the split case the
equation is
\begin{equation}\label{eq:split}
                    g_f(x)=\frac{p-1}{2p}.
\end{equation}
For $\mu$ the other two roots have real part greater
than one. For $\lambda$ the quadratic has one root in
$(0,1)$ and one greater than one. The value $x=1/\sqrt p$
cannot occur in any row, since its conjugate $-1/\sqrt p$
would then also be a root. At nonzero height $\gamma$ a
positive value of $p^{-\rho_0}$ requires
$\gamma\log p\in2\pi\Z$. Two distinct primes cannot have
commensurable logarithms. Hence $H_f$ has at most a simple
zero there and none for $\beta=1/2$.

\subsect{Real zeros}
For $1/2<\beta<1$ the ramified factors cost at most one
zero since $3p^{1-\beta}/(p+1)$ decreases strictly for
$p\ge2$. To count the split factors, consider on $v\ge3$
the function
\[
       F(v)=\frac{2v}{v+1}(1-g_f(x)),\qquad x=v^{-\beta}.
\]
We have excluded $2$ since $g_f(1/2)<1/4$ and $g_f$
decreases on $(0,1)$. At any solution of $F(v)=1$ we
have $x\le1/3$, since $g_f(1/3)\le1/3$. Now
\[
  \frac{\dd\log F}{\dd\log v}
   =\frac1{v+1}-\beta\,\frac{-xg_f'(x)}{1-g_f(x)} .
\]
For $0<x\le1/3$ the last quotient is greater than $1/2$.
It is respectively
\[
       \frac{3(1-x)^2}{3-3x+x^2},\qquad
       \frac{3-2x-x^2}{3+2x-x^2}.
\]
Every crossing of one is strictly downward. There can
therefore be at most one split factor vanishing at
$\beta$. This proves the remaining pole bound.
\end{proof}

\section{Two scales of the same zeta function}\label{sec:osc}

Set $G(X)=\cE_V(X,X^{-\nu})$ as in Theorem~\ref{th:zeros}.
The choice $\kappa=\nu$ gives $\delta>\nu$. On putting
\[
        D(y)=\int_1^2 V(r)B(\sqrt a\,r e^y)\dd r
\]
we have for all sufficiently large $x$
\begin{equation}\label{eq:G}
    G(e^x)=\Tr_f(2\nu x)+D((1+\nu)x)
                           +O_\eps(e^{(-\delta+\eps)x}).
\end{equation}
The average over $r$ will let us use absolutely convergent
inversion for both terms, including for the sharp interval.

\subsect{The transform}
For $\Re z>0$, termwise integration gives
\begin{align}
  \int_0^\infty \Tr_f(u)e^{-zu}\dd u
       &= C(1)D_3(1+z)/z^2,                                   \label{eq:f3}\\
  \int_\R D(y)e^{-zy}\dd y
       &=M(z)D_2(1+z)/z,\qquad
              M(z)=\int_1^2 V(r)(\sqrt a\,r)^z\dd r .
                                                                  \label{eq:f2}
\end{align}
In the second formula the lower endpoint for $q$ is
$y=\log(q/(\sqrt a\,r))$. In particular $D$ vanishes for
$y<-\log(2\sqrt a)$. The functions on the left are
continuous in their arguments before transformation, by
the positive part in $\Tr_f$ and integration in $r$ in $D$.
The right sides have removable singularities at zero by
\eqref{eq:D}. For example, for $P(n)=n^2+1$ the factor
$1-2^{1-s}$ contributes a further zero of $D_3$ at one.
Thus \eqref{eq:f3} and the decay in Theorem~\ref{th:uniform}
give
\[
   \int_0^\infty\Tr_f(u)\dd u
        =\int_0^\infty u\Tr_f(u)\dd u=0 .
\]
Already these two moments force two changes of sign, by
testing against an affine function with its zero at a
putative unique change of sign.

Now fix $x_0>0$ sufficiently large. By \eqref{eq:G}, the
transform $J(w)=\int_{x_0}^\infty G(e^x)e^{-wx}\dd x$
satisfies
\begin{equation}\label{eq:J}
 J(w)=\frac{2\nu C(1)}{w^2}D_3\left(1+\frac w{2\nu}\right)
    +\frac{M(w/(1+\nu))}w D_2\left(1+\frac w{1+\nu}\right)
    +J_0(w)
\end{equation}
initially for $\Re w>0$. The transform of the error and
the integrals over bounded initial ranges give $J_0$
holomorphic on $\Re w>-\delta$. Equations \eqref{eq:D}
and \eqref{eq:cont} now give meromorphic continuation of
$J$ to the half-plane
$\Re w>\max(-\delta,-4\nu/3,-(1+\nu)/2)$, which contains
$\Re w\ge-\nu$.

\subsect{A pole at the slower scale}
Suppose first that $\Delta$ is fundamental.
If $\Theta_K>1/2$, choose $1/2<b_0<\Theta_K$ and consider
the zeros $\rho_0=\beta+i\gamma$ of $Z$ with $\beta\ge b_0$
in the critical strip. If $\Theta_K=1/2$, take the
nonreal zeros on the critical line. In either set choose
a zero of smallest $|\gamma|$, breaking ties by taking
the largest $\beta$. Such a choice exists by discreteness.
At
\[
                  w_0=2\nu(\rho_0-1)
\]
the first term of \eqref{eq:J} has a pole by
Lemma~\ref{lem:poles}. The argument
$1+w_0/(1+\nu)$ in the second term has larger real part
than $\rho_0$ and strictly smaller absolute height if
$\gamma\ne0$. At height zero the tie rule applies.
Thus the second term is regular there. Taking $b_0$
arbitrarily close to $\Theta_K$ when $\Theta_K>1/2$ gives
poles of real part arbitrarily close to $2\nu(\Theta_K-1)$.
A smaller value of $\beta(G)$ would make the defining
integral of $J$ holomorphic at one of these poles.

The same choice, restricted throughout to nonreal zeros,
gives nonreal poles of real parts arbitrarily close to
$2\nu(\Theta_K^*-1)$. Indeed the second argument still
has nonzero imaginary part. These poles are unchanged
when $G$ is replaced by $G^*$. At a real pole $b'$ the
term $A_j/(w-b')^j$ of the principal part corresponds
to $A_j X^{b'}(\log X)^{j-1}/(j-1)!$ in the residue in
Theorem~\ref{th:all}. Its transform from $X_0$ recovers
that principal term up to an entire function. Thus the
transform $J^*$ for $G^*$ is regular on the real ray
$[-\nu,\infty)$.

\subsect{Counting with multiplicities}
For arbitrary $\Delta$ we show that $J$ has a nonreal
pole of order at least three in $\Re w\ge-\nu$. The
local bound \eqref{eq:exceptions} can cost individual
zeros. We count the poles that the second term of
\eqref{eq:J} could remove, using the contraction in height.

Let $N_K(T)$ count nontrivial zeros of $Z$ of height
in $(0,T]$, with multiplicity. We have
$N_K(T)\sim(T/\pi)\log T$ by the Riemann--von Mangoldt
formula for $\zeta$ and the fixed Dirichlet $L$-function
\cite[Chapter~5]{IK}. Put $\theta=2\nu/(1+\nu)$. For
each distinct zero $\rho_0$ counted here with
$\Re\rho_0\ge1/2$, let $m$ be its multiplicity, $k$
the order of vanishing of $H_f$ at $\rho_0$, and $m'$
the order of vanishing of $Z$ at $1+\theta(\rho_0-1)$,
using zero for a nonzero value.

At $w_0=2\nu(\rho_0-1)$ the first term of \eqref{eq:J}
has pole order $3m-k$ if positive, while the second term
has pole order at most $2m'$. In the absence of a pole
of $J$ of order at least three we would have
$m\le 3m-2\le k+2m'$ for every such $\rho_0$. By symmetry
about the critical line, injectivity of the contraction
and \eqref{eq:exceptions}, this implies
\[
           \tfrac12 N_K(T)\le O_P(T)+2N_K(\theta T).
\]
Since $2\theta<1/2$, this is impossible for large $T$.
The resulting pole alone gives $\beta(G)\ge-\nu$.

\subsect{Both signs}
We give the positivity argument of Landau in the form
needed here, as in \cite[Lemma~2.5 and Proposition~2.8]{HKMS}. Suppose that $J$ has a pole of order $m_1$
at $\sigma_0+i\tau$ with $\tau\ne0$, $\sigma_0\ge-\nu$,
and leading Laurent coefficient $A$. If $J$ is regular
on the real ray $[\sigma_0,\infty)$, then for either sign
\begin{equation}\label{eq:omega}
       \limsup_{x\to\infty}
       \frac{\pm G(e^x)}{e^{\sigma_0 x}x^{m_1-1}}
                  \ \ge\ \frac{|A|}{(m_1-1)!}.
\end{equation}
Indeed, if this fails, for some $0<c<|A|/(m_1-1)!$
the function $ce^{\sigma_0 x}x^{m_1-1}\mp G(e^x)$ is
nonnegative on a final ray. Its transform there is
\[
             \frac{c(m_1-1)!}{(w-\sigma_0)^{m_1}}
                       \mp J(w)
\]
up to an entire function. This transform converges for
$\Re w>\sigma_0$. Otherwise it would be regular at
its finite real abscissa of convergence. Expand about a
real point just to the right in a disc reaching to the
left of that abscissa. In the direction of decreasing
real part the exponential series under the integral has
nonnegative terms. Monotone convergence would then give
convergence to the left of the abscissa. Now compare
the modulus of the transform at $\sigma+i\tau$ with its
value at $\sigma>\sigma_0$. Multiplying by
$(\sigma-\sigma_0)^{m_1}$ and letting $\sigma$ decrease
to $\sigma_0$ gives $|A|\le c(m_1-1)!$, a contradiction.

Apply \eqref{eq:omega} to $G^*,J^*$ at the pole just
obtained by counting. This proves the claimed $\Omega_\pm$
estimate for $G^*$. For fundamental $\Delta$ the nonreal
poles selected individually give the lower exponent
$2\nu(\Theta_K^*-1)$ for both signs. When $Z$ has no real
zero on $[1/2,1)$, $G^*=G$ by \eqref{eq:J} and
$\Theta_K^*=\Theta_K$. For $n^2+1$ the alternating
series for $(1-2^{1-s})\zeta(s)$ and $L(s,\chi_{-4})$
are both positive on $0<s<1$, so this condition holds.

\subsect{The upper bound}
We work first with $G$. For $\Theta_K=1$ the upper
bound follows from Theorem~\ref{th:uniform}. Otherwise,
for small fixed $\eps>0$ and any $\eta>0$,
\begin{equation}\label{eq:little}
   1/Z(s)\ll_{K,\eps,\eta}(1+|\Im s|)^\eta
                    \qquad(\Re s\ge\Theta_K+\eps).
\end{equation}
For completeness, at large height $t$ take the branch
of $\log Z$ given at $2+it$ by the Euler product. In
the disc about that point of radius $2-\Theta_K-\eps/2$,
Borel--Carath\'eodory gives $O_\eps(\log|t|)$ from the
polynomial growth of $Z$ in the disc of radius
$2-\Theta_K-\eps/4$. In the disc of radius $1/2$ the
logarithm is bounded. The three circles theorem at radius
$2-\Theta_K-\eps$ thus gives $O_\eps((\log|t|)^b)$ with
$b<1$. This proves \eqref{eq:little}, the remaining
ranges following by compactness or absolute convergence.

The same bound holds for each $D_j$ by \eqref{eq:D}.
On fixed vertical strips $M(z)\ll (1+|\Im z|)^{-1}$
by partial integration. Thus the inverse integrals in
\eqref{eq:f3} and \eqref{eq:f2} are absolutely convergent
and can be shifted to $\Re z=\Theta_K-1+\eps$. We obtain
\[
           \Tr_f(u),\ D(u)
              \ll_\eps e^{(\Theta_K-1+\eps)u}\qquad(u\ge0).
\]
Since $1+\nu>2\nu$ and $\delta>\nu$, \eqref{eq:G}
gives $\beta(G)\le 2\nu(\Theta_K-1)$.

For $G^*$ replace $\Theta_K$ by $\Theta_K^*$. If
$\Theta_K^*=1$, use the preceding bound and the finite
sum of residues. Otherwise the proof of \eqref{eq:little}
is unchanged at large height. Choose arbitrarily small
$\eps>0$ so that $\Theta_K^*+\eps<1$ and the shifted
line avoids all real zeros. The shifts in \eqref{eq:f3}
and \eqref{eq:f2} may now meet real poles. Each residue
in \eqref{eq:G} with resulting exponent $b'\ge-\nu$
is removed in $G^*$, with the residues added if both
terms have a pole at $b'$. Residues further left, and
any terms removed in $G^*$ whose poles were not crossed,
are bounded by $O_\eps(e^{2\nu(\Theta_K^*-1+2\eps)x})$.
Indeed a pole left of a shifted line contributes a
polynomial in $x$ times an exponential of rate at most
$2\nu(\Theta_K^*-1+\eps)$ at either scale. Hence
$\beta(G^*)\le2\nu(\Theta_K^*-1)$, which completes the
proof of both theorems.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the research, proofs, writing, literature search, programming
and internal reviews. No part is claimed to have been verified
and understood by a human. The supplementary files
\texttt{Plateau.lean} and \texttt{plateau\_checks.py} address
selected algebraic identities and finite examples. They do
not verify the analytic estimates or the full theorems.

\end{document}